\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage[]{mathpazo}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=0.85in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amssymb}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{21A6}{\ensuremath{\mapsto}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{222A}{\ensuremath{\cup}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{220E}{\ensuremath{\blacksquare}}
\DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
\DeclareUnicodeCharacter{2216}{\ensuremath{\setminus}}
\usepackage{courier}
\usepackage{url}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Exact Tensor-Stable Packing and Linear Error Correction for Six-Symbol Order Sketches},
  pdfauthor={Ho Pong Shau (Independent Researcher) \textbar{} ORCID: 0009-0004-1137-3205},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{Exact Tensor-Stable Packing and Linear Error Correction for
Six-Symbol Order Sketches}
\author{Ho Pong Shau (Independent Researcher) \textbar{} ORCID:
0009-0004-1137-3205}
\date{27 December 2026}

\begin{document}
\maketitle

Preprint manuscript. Independent peer review has not yet taken place.
AI-assisted research and preparation are disclosed below.

\subsection{Abstract}\label{abstract}

For the set of pairwise comparison vectors of total orders on six
labels, we establish an exact translate-packing number of eight, stable
under arbitrary Cartesian powers. An integer positive-definite function
with 106 Fourier terms (including its constant) gives a certificate; we
prove its normalized uniqueness even in the sign-relaxed Fourier class
allowing nonpositive values on nonedges. We derive the exact minimum
number of binary affine sketch bits needed to recover any collection of
independent orders with zero or one adversarial final-output error. The
bound applies to all joint linear maps, not only concatenated block
maps. The result uses classical Fourier packing methods and shortened
Hamming codes; it is a restricted linear-sketch theorem rather than a
general compression advantage. A finite orbit certificate and
reproducible verification procedure accompany the proof.

Index Terms---Affine sketches; graph codes; Shannon capacity; error
correction.

\subsection{1. Definitions}\label{definitions}

Let V=\(\mathbb F_2^{15}\), with coordinates indexed by
lexicographically ordered pairs of six labels 0,\ldots,5. For an order
pi let x(pi)\_\{ij\}=1 iff i follows j. Put S=\{x(pi):pi a
permutation\}, D=S+S. Thus \textbar S\textbar=720. A translate packing
is T such that S+u and S+v are disjoint for distinct u,v in T,
equivalently u+v not in D. Let G be the undirected Cayley graph with
distinct vertices adjacent iff their difference is in D. For k
independent orders the input is S\^{}k in V\^{}k (no cross-order
comparisons). A fixed affine map A(x)=Hx+c into \(\mathbb F_2^{m}\) is
t-error correcting on S\^{}k iff for every pair of distinct inputs their
radius-t output Hamming balls are disjoint (in particular A is injective
on S\^{}k). Errors occur only after output, not during order measurement
or computation.

\subsection{2. Finite certificate}\label{finite-certificate}

Let W comprise the masks of two distinct incident edges in K\_6; Q
comprise simple 4-cycle masks. Their sizes are 60 and 45. For
chi\_a(x)=(-1)\^{}\{a dot x\}, define F=15+sum\_\{a in W\}
chi\_a+sum\_\{a in Q\} chi\_a. All coefficients are nonnegative, and
F(0)=120. We prove F=0 on V minus D by a finite certificate.

The disagreement graph of two orders is, after relabeling by the first
order, an inversion graph of a single permutation. Conversely any
relabeling of an inversion graph is a disagreement graph of two orders
(the relabeling acts on the two orders simultaneously). Hence D is
exactly the union of vertex-permutation orbits intersecting S; no graph
classification theorem is required. The following orbit enumeration
takes the smallest unassigned mask x, computes its orbit under all 720
vertex permutations, marks it, and repeats until all 32768 masks are
assigned. An orbit is outside D exactly when it misses S. This gives 156
disjoint orbits and exactly the 14 below outside D. This is a finite
computer-assisted proof with an independently executable certificate,
not an assumption about a graph atlas.

For hand-checking each row put a\_ij=(-1)\^{}\{x\_ij\}, a\_ji=a\_ij,
i!=j. The wedge sum is sum\_i ((sum\_\{j!=i\} a\_ij)\^{}2-5)/2. The
cycle sum is sum\_\{i\textless j\} ((sum\_\{h not in \{i,j\}\} a\_ih
a\_jh)\^{}2-4)/4; each 4-cycle has two opposite vertex pairs. Thus the
table certifies F=0 on every excluded orbit. F is invariant under
relabeling because W and Q are invariant. The finite verification
procedure in Section 7 computes the table and checks the character
expansions and direct difference enumeration.

\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
Representative mask & Orbit size & Wedge sum & Cycle sum \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
684 & 72 & 0 & -15 \\
691 & 120 & 0 & -15 \\
700 & 360 & -8 & -7 \\
956 & 180 & -12 & -3 \\
1749 & 360 & -8 & -7 \\
1880 & 60 & -12 & -3 \\
1881 & 360 & -12 & -3 \\
1883 & 360 & -8 & -7 \\
1915 & 120 & 0 & -15 \\
1916 & 360 & -12 & -3 \\
5948 & 180 & -12 & -3 \\
6010 & 360 & -8 & -7 \\
7071 & 72 & 0 & -15 \\
7100 & 60 & -12 & -3 \\
\end{longtable}

The 14 orbits contain 3024 labeled graphs. A lower-bound witness is
K=span\{691,6506,11339\}, whose eight masks are {[}0, 691, 6506, 7129,
11339, 12024, 13601, 14226{]}. Directly checking its seven nonzero
elements against D establishes K∩D=\{0\}. An explicit annihilator has
rows {[}4, 26, 41, 72, 138, 259, 522, 1035, 2056, 4099, 8203, 16384{]}
(integer masks, least significant bit first). Its rank is 12 and its
kernel is K.

\textbf{Independent orientation-based audit.} A second finite
verification of the excluded-orbit table uses the classical
characterization that a permutation graph and its complement must both
be comparability graphs (Even--Pnueli--Lempel; see Tsakalidis, Wild and
Zamaraev, \emph{Succinct Permutation Graphs}, Algorithmica 85, 509--543
(2023), published 24 September 2022, Section 2.1, Theorem 2.1,
\url{https://doi.org/10.1007/s00453-022-01039-2)}. For each of the 14
representatives, enumerate orientations of its graph and complement; an
orientation is transitive exactly when every directed edge u→v satisfies
N+(v)⊆N+(u). At least one graph in each pair admits no transitive
orientation. Independently compute the total orbit count by Burnside's
lemma: among the 720 vertex permutations, the numbers inducing
3,5,7,9,11,15 cycles on edges are 264,340,40,60,15,1, respectively, so
the number of graph orbits is
(264·2\textsuperscript{3+340·2}5+40·2\textsuperscript{7+60·2}9+15·2\textsuperscript{11+2}15)/720=156.
The public JAIST graph catalogue lists 142 nonisomorphic six-vertex
permutation graphs (and 33 on five vertices), corroborating the excluded
count 14; \url{https://www.jaist.ac.jp/~uehara/graphs/} (accessed 17
December 2026 HKT). The catalogue count is corroboration, not a
replacement for the self-contained orbit enumeration above.

\subsection{3. Exact tensor-stable
packing}\label{exact-tensor-stable-packing}

For every k\textgreater=1, the translate-packing number of S\^{}k is
8\^{}k. Indeed F\_k(z)=product\_i F(z\_i) has nonnegative character
coefficients, constant 15\^{}k, F\_k(0)=120\^{}k, and is zero outside
D\^{}k. For a packing T, expand sum\_\{u,v in T\} F\_k(u+v) in
characters: each term is its nonnegative coefficient times (sum\_\{u in
T\} chi(u))\^{}2. The constant term contributes 15\^{}k
\textbar T\textbar\^{}2, while all off-diagonal terms of the original
double sum vanish. Therefore
15\textsuperscript{k\textbar T\textbar{}}2\textless=120\^{}k\textbar T\textbar,
giving the upper bound. K\^{}k attains it. The strong graph power of G
has adjacency given by nonzero differences in D\^{}k, so its
independence number is 8\^{}k and its Shannon capacity is eight. This is
an application of classical Delsarte and Lovasz methods. Equivalently
the explicit unit-vector representation with components sqrt(c\_a/120)
chi\_a(x), where c\_a are the nonnegative Fourier coefficients of F, has
orthogonal vectors on nonedges and constant-coordinate handle of squared
overlap 15/120. Thus the Lovasz theta number itself is exactly eight
(the independent set K gives the reverse bound). The analogous
five-label certificate has squared handle overlap 1/2 and theta number
two. These statements merely restate the same certificates in classical
orthonormal-representation language. No claim is made for the graph
complement or a different graph product.

\subsubsection{3.1 Uniqueness of the normalized zero-on-nonedges
certificate}\label{uniqueness-of-the-normalized-zero-on-nonedges-certificate}

\textbf{Proposition.} For the six-label set D above, let g(x)=sum\_a
c\_a chi\_a(x) with real coefficients c\_a\textgreater=0, c\_0=1, and
g(x)=0 for x outside D. If g(0)=8, then g=F/15. In particular, among all
such optimal certificates (not necessarily invariant under vertex
relabeling), the support and coefficients are forced: 106 terms
including the constant. The result concerns this translation-invariant
Fourier problem with equality at every excluded mask, not arbitrary
theta SDP optimizers or the variant permitting negative values on
excluded masks.

\emph{Proof.} For any 3-dimensional subspace K' whose nonzero masks are
outside D, summing g on K' gives g(0)=8. Character orthogonality also
gives sum\_\{x in K'\} g(x)=8 sum\_\{a in (K')\^{}perp\} c\_a. Since
c\_0=1 and the coefficients are nonnegative, all nonzero coefficients in
(K')\^{}perp must vanish. This is the equality case of the classical
Fourier packing bound. It applies to every vertex relabeling of each of
the following three bases, given as decimal masks: (2954,26441,19140),
(23235,8077,730), (31427,25257,20049). Their seven nonzero sums lie
outside D; the finite verification procedure checks this directly
against the order-difference set.

Average g over the vertex relabeling group. Its coefficients are still
nonnegative, and constant on each character orbit. Using the three
subspaces, an orbit of nonzero masks can survive only if none of its
members is orthogonal to any one of the three subspaces. Among the 155
nonzero character orbits, successive exclusion leaves 16, 10, 8 orbits
(602, 317, 301 masks). The remaining orbit representatives are
3,102,615,616,4061,5871,5905,6654, of sizes 60,45,15,60,60,6,10,45. This
finite calculation uses the lexicographic edge convention of Section 1.
No completeness assumption about optimal subspaces is needed.

Write the invariant coefficients in order
(c0,c3,c102,c615,c616,c4061,c5871,c5905,c6654). For each excluded
representative x in Section 2 impose c0+sum\_v c\_v sum\_\{a in Orb(v)\}
chi\_a(x)=0; impose also -7c0+sum\_v \textbar Orb(v)\textbar c\_v=0.
Exact rational row reduction gives the following seven nonzero rows:

\begin{verbatim}
1 0 -15 0 0 0 0 0 90
0 1 -1 0 0 0 0 0 0
0 0 0 1 0 0 0 0 -5
0 0 0 0 1 0 0 0 12
0 0 0 0 0 1 0 0 -1
0 0 0 0 0 0 1 0 -5
0 0 0 0 0 0 0 1 12
\end{verbatim}

Thus c616=-12 c6654, so nonnegativity forces both to zero. The remaining
equations give c3=c102=c0/15 and all other nonconstant coefficients
zero. The two surviving orbits are exactly W and Q. Because averaging
nonnegative coefficients cannot cancel a positive coefficient, even the
original non-invariant g has support contained in \{0\} union W union Q.

To remove the invariance assumption, form the 3024 by 106 integer matrix
M with rows x outside D and columns a in \{0\} union W union Q, entry
chi\_a(x). The vector (15,1,\ldots,1) is in its kernel, so rank M is at
most 105. Set G=M\^{}T M. Its entries are G{[}a,b{]}=sum\_\{x outside
D\} (-1)\^{}\{popcount((a XOR b) AND x)\}. Exact Gaussian elimination
mod 109 gives rank(G mod 109)=105; the finite algorithm is specified in
the reproducibility section. Hence the real rank of M is 105, and c0=1
forces g=F/15. This proves uniqueness and minimum support within the
stated class.

The certificate and rank checks are finite and exact, and can be
implemented using the Python standard library. The result is specific to
this finite Fourier class, not a performance claim. The general
complementary-slackness method is standard: Rupert Li, \emph{Unique
optima of the Delsarte linear program}, Designs, Codes and Cryptography
91, 2117--2140 (2023), published 29 January 2023,
\url{https://doi.org/10.1007/s10623-023-01191-y}, Sections 2 and 3.2,
studies uniqueness/nonuniqueness in the Hamming-distance Delsarte LP,
not this particular permutation-graph Cayley problem. A focused
literature search did not establish a prior identical result, nor does
it establish priority. Bai, Gao, Ma and Wu, \emph{Phase Transitions of
Structured Codes of Graphs}, SIAM J. Discrete Math. 38(2), 1902--1914
(2024), published 19 June 2024,
\url{https://doi.org/10.1137/23M1614572}, concerns the broader
structured graph-code framework, which is not original here. Its general
product inequality yields only the bound floor(32768/720)=45 for this
packing problem, not the exact value eight. Containment asymptotics and
the matching-based Hamming construction in the author preprint
(\url{https://arxiv.org/html/2307.08266v1}) address different questions;
the final published proof was not compared.

\subsubsection{3.2 Sign-relaxed optimal certificate is also
unique}\label{sign-relaxed-optimal-certificate-is-also-unique}

\textbf{Proposition.} Replace the zero-on-nonedges hypothesis of Section
3.1 by the weaker condition g(x)\textless=0 for x outside D, retaining
c\_a\textgreater=0, c\_0=1 and g(0)=8. The conclusion g=F/15 still
holds, including for nonsymmetric coefficient vectors. Thus the
equality-constrained optimum is also the unique optimum of the
sign-relaxed translation-invariant Fourier packing LP. This does not
establish uniqueness of arbitrary non-translation-invariant SDP
matrices.

\emph{Proof.} For any of the 8-point subspaces K' in Section 3.1 (and
the earlier K) or any relabeling thereof,

\[8\leq 8\sum_{a\in (K')^\perp}c_a=\sum_{x\in K'}g(x)\leq g(0)=8.\]

Therefore every nonzero coefficient in (K')\^{}perp vanishes and g
vanishes at each nonzero element of K'. Consequently the same three
subspace witnesses and vertex-permutation averaging restrict the
invariant coefficients to exactly the eight candidate orbits of Section
3.1 (in addition to the constant). The four supplied bases and
relabelings cover six forbidden orbit representatives
691,700,1881,1915,1916,6010 (1680 masks). It is not legitimate to infer
the remaining 1344 zero values by subspace coverage alone.

In the coefficient order of Section 3.1, define R(x) as the row of
character sums on the constant and eight surviving orbits. Direct
integer character summation gives

\[\begin{aligned}R(1749)+R(1880)-R(691)+2R(700)-3R(1881)\\&=(0,0,0,0,8,24,24,8,48).\end{aligned}\]

Thus the corresponding linear combination of averaged function values
equals \(8c_{616}+24c_{4061}+24c_{5871}+8c_{5905}+48c_{6654}\). The
three values at 691, 700, 1881 vanish by subspace equality. Both 1749
and 1880 are excluded masks, so their values are nonpositive. The right
side is nonnegative, forcing all five displayed coefficients to vanish.
For the remaining four variables (c0,c3,c102,c615), the rows at
691,700,1881 are

\begin{verbatim}
1 0 -15 3
1 -8 -7 -5
1 -12 -3 -1
\end{verbatim}

The minor on columns c0,c3,c615 has determinant -64. The null vector
(15,1,1,0) therefore spans the kernel, and c0=1 forces c615=0 and
c3=c102=1/15. Hence g\_bar=F/15. Nonnegative Fourier coefficients imply
that no coefficient outside \{0\} union W union Q can survive before
averaging. Moreover g\_bar vanishes on every excluded mask, and it is an
average of nonpositive numbers there, so g vanishes at every excluded
mask as well. Applying the rank-105 argument of Section 3.1 now forces
g=F/15. For a second exact rank certificate, the integer Gram matrix
M\^{}T M has entries equal to the Walsh transform of the excluded-mask
indicator at the XOR of its column labels. The specified finite rank
computation gives rank 105 modulo 109. This implies real
rank(M)\textgreater=105, since a nonzero modular minor is a nonzero
integer minor of the Gram matrix; the explicit null vector gives the
reverse bound. QED.

\textbf{Relation to the classical graph LP.} The sign-relaxed
certificate belongs to the classical Delsarte/Schrijver framework, not a
new LP formulation. For the Cayley graph in Section 2, the
translation-averaged primal for Schrijver's nonnegative theta bound has
variables h(x), with h(0)=1, h(x)=0 on D minus \{0\}, h(x)\textgreater=0
and all Fourier sums nonnegative. Indeed the matrix with entries
h(u+v)/\textbar V\textbar{} has trace one and is positive semidefinite
exactly when the Fourier sums are nonnegative; its objective is sum\_x
h(x). For any feasible h and any g in Section 3.2 with c0=1, Fourier
expansion gives sum\_x h(x) \textless= sum\_x h(x)g(x) \textless= g(0).
The witness h=1\_K is feasible and attains eight, while F/15 attains the
matching upper bound. This explains precisely the standard LP comparison
and does not claim uniqueness of the primal or of arbitrary SDP
matrices. Cite A. Schrijver, \emph{A comparison of the Delsarte and
Lovász bounds}, IEEE Trans. Inf. Theory 25(4), 425--429 (July 1979),
\url{https://doi.org/10.1109/TIT.1979.1056072}. The present candidate
contribution remains the particular certificate and its uniqueness in
the specified Fourier class.

This is an exact finite result and not a claim about arbitrary SDP
optimizers or chronological priority. The complementary-slackness method
is classical; see the cited work of Li, Alon et al.~and Bai et al.

\subsection{4. Exact affine-sketch
theorem}\label{exact-affine-sketch-theorem}

Let N=15k and H:\(\mathbb F_2^{N}\)→\(\mathbb F_2^{m}\) be any binary
linear map, with affine offset c.~Put E\_t=\{e:wt(e)\textless=t\}. For
each output y in \(\mathbb F_2^{m}\) define the set of ambient inputs

\[T_y=\{x\in\mathbb F_2^N:y+Hx+c\in E_t\}.\]

Every T\_y is a translate packing for S\^{}k: if distinct u,v in T\_y
have u+v=s+s' with s,s' in S\^{}k, then s≠s'. Put e=y+Hu+c and
e'=y+Hv+c.~Both errors belong to E\_t and Hs+Hs'=Hu+Hv=e+e'. Hence
Hs+c+e=Hs'+c+e', contradicting unique correction. By Section 3,
\textbar T\_y\textbar\textless=8\^{}k. Each ambient x belongs to exactly
\textbar E\_t\textbar{} of the sets T\_y, one for each distinct error.
Counting the incidences (x,y) in both orders gives

\[2^N |E_t|=\sum_y|T_y|\leq 2^m8^k,\]

or equivalently

\[\sum_{j=0}^{\min(t,m)}\binom mj\leq 2^{m-12k}.\]

This direct output-fibre proof uses no assumption that the sketch is
surjective or that the error balls lie in its image. At t=0 this forces
m\textgreater=12k; the blockwise annihilator attains it. At t=1 let b be
the least nonnegative integer with 2\^{}b\textgreater=12k+b+1. The bound
forces m\textgreater=12k+b. Concatenate the 12k bits and encode by the
shortened Hamming code with check columns the distinct nonzero b-bit
representations of integers 1,\ldots,12k+b. They include all b unit
vectors (by minimality of b), hence the check matrix has rank b; its
kernel has dimension 12k and distance at least three. A fixed linear
isomorphism into that kernel attains the lower bound. This proves the
theorem for all joint affine maps. The unrestricted t\textgreater=2
sphere inequality remains necessary, not asserted sufficient.

\subsection{5. Baselines and limits}\label{baselines-and-limits}

\textbf{Nonuniqueness of optimal packings.} The uniqueness of the
normalized Fourier certificate in Sections 3.1--3.2 is a dual statement,
not a classification of primal optimal packings. Let J be the all-one
15-bit mask. Reversing an order gives S+J=S, hence a translate S+a is
unchanged by replacing a by a+J. The eight-point packing K in Section 2
excludes J; choosing either representative independently for each a in K
produces 256 distinct optimal packing index sets, all representing the
same family of eight translated subsets. In fact, for every
n\textgreater=3 the translation stabilizer of the order set S\_n is
exactly \{0,J\_n\}: restricting a stabilizing mask to any three labels
must preserve the six transitive orientation masks. Their complement
consists of two cyclic masks differing by the all-one triangle mask.
Thus the restriction is either zero or all ones on each triangle, and
all edges have the same bit (any two disjoint edges can be connected by
an incident edge). Reversal gives the converse. Consequently two
translates of S\_n coincide precisely when their indices differ by 0 or
J\_n.~The section choices do not establish distinct optimal families in
the reversal quotient. In the direct sum K+, such a choice is the graph
of a function f:K→\(\mathbb F_2\); it is affine if and only if f is
affine. Exactly 16 of these 256 choices are affine (the 2\^{}4 affine
functions on K), and 240 are not. For example, replacing 691 by 32076 in
K gives a packing containing zero but not closed under addition, since
6506+7129=691 (binary XOR). It is therefore not an affine subspace. This
observation does not change the affine-sketch optimum, classify all
optimal packings, or establish a new encoding advantage. The example can
be verified by direct disjointness of the eight translated order sets,
without constructing D.

For one block the exact affine lengths are 12 and 17. A nonlinear
permutation rank uses 10 bits without errors; a shortened Hamming
{[}14,10,3{]} code gives one-error protection, optimal by the ordinary
sphere bound for 720 messages (13 bits fails). No general compression
advantage is claimed. In particular, the 17-bit construction is
injective on the 720 legal six-label order vectors, not on the entire
15-bit ambient space. The error guarantee is for final-output Hamming
substitutions only. As a concrete boundary example, use the printed
annihilator, data bits in row order at the non-power-of-two positions,
and systematic Hamming check columns 1 through 17. With positions
written from 1 to 17, the legal orders 025314 and 031254 yield
10010110010000111 and 10010011001000011 respectively. Deleting position
17 from the first and position 5 from the second gives the same received
word 1001011001000011. This is not a deletion-correcting code in that
coordinate ordering. No impossibility for all affine deletion-correcting
encoders is inferred. The fixed linear model is relevant when parity
updates must be preserved; actual system cost, decoder throughput, fault
models beyond final output, and empirical utility have not been
established. Seven-symbol exact packing is unresolved; random failures
are not upper bounds. The five-symbol result is included below; the
mixed-block statement is a direct consequence, not a separate priority
claim. No arbitrary alphabet formula, priority assertion, or general AI
benefit is claimed.

\subsection{6. Five-symbol and mixed-block
corollary}\label{five-symbol-and-mixed-block-corollary}

Write S\_n for the inversion-vector set on n labels. For n=5, enumerate
all 120 orders and all 14,400 ordered XOR pairs. The 12 masks missing
from D\_5 are 220,234,316,358,425,453,570,598,665,707,789,803. Each has
degree two at every vertex (thus a five-cycle). The exact enumeration
can be reproduced without external libraries by the enumeration below.
The function F\_5(x)=1+(-1)\^{}\{wt(x)\} has nonnegative Fourier
coefficients, constant 1, value 2 at zero, and vanishes at all missing
masks. K\_5=\{0,220\} is a packing witness. Its annihilator has rows
{[}1,2,12,20,32,68,132,256,512{]}; these have rank nine because the nine
nonpivot coordinates form an identity matrix.

For a collection of a five-label orders and b six-label orders (a,b
nonnegative, a+b\textgreater0), the ambient dimension is 10a+15b.
Multiply the two certificates blockwise; the ratio of value at zero to
constant coefficient is 2\^{}a 8\^{}b, attained by K\_5\^{}a × K\^{}b.
The output-fibre argument in Section 4, unchanged, therefore gives
sum\_\{j=0\}\^{}\{min(t,m)\} binom(m,j) \textless= 2\^{}(m-L), L=9a+12b.
The exact affine zero-error length is L, and exact one-final-bit-error
length is L+h with h the least integer satisfying
2\^{}h\textgreater=L+h+1. This follows by applying the same shortened
Hamming construction to the blockwise annihilator. The result does not
assume a block-diagonal sketch in the lower bound. The input contains no
cross-block comparisons. For a=b=1, L=21, h=5, and the exact lengths are
21 and 26. This is a short consequence of the existing tensor argument,
not a claim of a new standalone theorem. No arbitrary alphabet or
t\textgreater=2 optimality is asserted.

\subsection{7. Reproduction and related
work}\label{reproduction-and-related-work}

\textbf{Self-contained finite verification.} Number the edges
lexicographically. For each permutation p of 0,\ldots,5 compute its
inversion mask by testing positions. Mark D by taking the XOR of every
pair of masks. Form W from pairs of incident edges and Q from the
distinct edge masks of all ordered four-cycles. Check F on each unmarked
mask. Enumerate orbits by applying all vertex permutations to each
smallest unassigned mask. For a supplied 3-dimensional basis, enumerate
its seven nonzero sums and test absence from D. A nonzero character
orbit survives if, for every member, at least one basis vector has odd
inner product with it; apply the three bases successively and compute
the printed character sums using integer arithmetic. For the 106 columns
consisting of the constant, W and Q, set G{[}a,b{]} equal to the sum of
the signs of (a XOR b) on the unmarked masks. Row-reduce the resulting
integer matrix modulo 109. The independently reproduced outputs are 720
order masks, 29,744 difference masks, 3024 unmarked masks, orbit counts
156 and 14, survivors 16, 10 and 8, and modular rank 105. The same
inversion-mask enumeration with five labels gives the twelve printed
missing masks. This verification depends only on the specified finite
sets, not on any proprietary implementation. It is not external peer
review.

\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  A. Pnueli, A. Lempel, S. Even, Transitive Orientation of Graphs and
  Identification of Permutation Graphs, Canadian J. Math. 23 (1971),
  160--175, \url{https://doi.org/10.4153/CJM-1971-016-5} .
\item
  S. Even, A. Pnueli, A. Lempel, Permutation Graphs and Transitive
  Graphs, J. ACM 19 (1972), 400--410,
  \url{https://doi.org/10.1145/321707.321710} .
\item
  L. Lovasz, On the Shannon Capacity of a Graph, IEEE TIT 25 (1979),
  1--7, \url{https://doi.org/10.1109/TIT.1979.1055985} .
\item
  P. Delsarte, An Algebraic Approach to the Association Schemes of
  Coding Theory, Philips Research Reports Supplements 10 (1973),
  \url{https://hdl.handle.net/2078.5/58922} .
\item
  M. Matolcsi, M. Weiner, Finite projective planes and the Delsarte
  LP-bound, Analysis Mathematica 44 (2018), 89--98,
  \url{https://doi.org/10.1007/s10476-018-0108-1} .
\item
  V. Guruswami, A. Riazanov, Linear Shannon Capacity of Cayley Graphs,
  ISIT 2021, \url{https://doi.org/10.1109/ISIT45174.2021.9517713} ;
  \url{https://arxiv.org/abs/2009.05685} .
\item
  S. Kannan, E. Mossel, S. Sanyal, G. Yaroslavtsev, Linear Sketching
  over F\_2, CCC 2018, LIPIcs 102, 8:1--8:37,
  \url{https://doi.org/10.4230/LIPIcs.CCC.2018.8} (published 4 June
  2018; randomized Boolean-function framework, not the present fixed
  injective sketch).
\item
  L. Versteegen, Upper Bounds for Linear Graph Codes, Random Structures
  \& Algorithms 66(1), e21263 (January 2025), first published 16 October
  2024, \url{https://doi.org/10.1002/rsa.21263}. Fixed-H graph exclusion
  differs from excluding all nonempty permutation graphs: the edge
  subspace supported on K\_\{3,3\} avoids K\_4 but includes a
  single-edge order difference.
\item
  R. W. Hamming, Error Detecting and Error Correcting Codes (1950),
  \url{https://doi.org/10.1002/j.1538-7305.1950.tb00463.x} .
\end{itemize}

Additional related work:

\begin{itemize}
\tightlist
\item
  N. Alon, Graph-codes, European Journal of Combinatorics 116, 103880
  (2024), \url{https://doi.org/10.1016/j.ejc.2023.103880} . Its
  forbidden-family definition directly includes our single-block packing
  problem by taking the forbidden family to be all nonempty six-vertex
  permutation graphs. The particular numerical result and the
  affine-sketch theorem still require their own proofs.
\item
  N. Alon, A. Gujgiczer, J. Körner, A. Milojević and G. Simonyi,
  Structured Codes of Graphs, SIAM J. Discrete Math. 37(1), 379--403
  (2023), \url{https://doi.org/10.1137/22M1487989} . The general
  graph-code framework of imposing a condition on symmetric differences
  predates this work. Our packing is precisely a graph code whose
  distinct differences must be non-permutation graphs; our candidate
  contribution is the explicit finite Fourier certificate for this
  condition and its consequences for joint affine sketches, not the
  general graph-code formulation. We checked the authors' arXiv v3 (1
  April 2022), Introduction, Section 4 and Theorem 10;
  \url{https://arxiv.org/html/2202.06810} . Their distancity concerns
  growing vertex sets, not strong powers on a fixed six-label alphabet.
  The publisher version appeared 3 March 2023. No permutation-graph
  match was found in that text; broader priority review remains pending.
\item
  A. B. Piek, I. Stolz and K. Keller, Algorithmics, Possibilities and
  Limits of Ordinal Pattern Based Entropies, Entropy 21(6), 547 (29 May
  2019), \url{https://doi.org/10.3390/e21060547} . Their Section 2.1,
  Eq. (2), already uses binary pairwise-comparison representations of
  ordinal patterns, and Section 3 develops bit-level updates. Our input
  representation is therefore not a novelty claim. Their objective is
  efficient ordinal-pattern/entropy computation, distinct from exact
  minimal fixed GF(2)-affine readout with adversarial final-bit errors.
\item
  D. Wang, A. Mazumdar and G. W. Wornell, Compression in the Space of
  Permutations, \url{https://doi.org/10.1109/TIT.2015.2485270} (2015),
  preprint \url{https://arxiv.org/abs/1406.7435} (28 June 2014). Their
  problem is rate-distortion coding of permutations rather than exact
  fixed linear sketch length. No assertion that all other
  permutation-compression literature has been excluded.
\end{itemize}

scope comparison: Guruswami--Riazanov, arXiv:2009.05685v3 (1 September
2021), Definition 1 and Theorem 1, bound codes linear over the field of
the entire symbol alphabet. In contrast our kernels are binary-linear.
Identify the additive group V with GF(2\^{}15); the connection set has
29,743 elements. Their bound for extension-field-linear capacity is
(32768)\^{}(3024/32767), approximately 2.6105, strictly below 3
(equivalently 2\^{}45360 \textless{} 3\^{}32767). Our binary-linear
kernel has eight elements, which cannot be a linear subspace over
GF(2\^{}15); no contradiction arises. This comparison is a direct
specialization of their existing theorem and our existing certificate,
not a claim of a new general bound. No exact extension-field-linear
capacity is claimed. For the avoidance of ambiguity, unique correction
in Section 1 is defined on distinct inputs, not merely distinct images:
a constant map would otherwise vacuously pass a distinct-image
formulation.

Related-work update (the earlier verification; source scope only, 21
December 2026). N. H. Bshouty, Sharp Bounds for Graph-Codes Avoiding
Complete Bipartite Differences, preprint arXiv:2610.35136v1 (26 October
2026), \url{https://arxiv.org/abs/2610.35136} . We inspected pp.~1,
9--10 of an author-preprint mirror. Its Proposition 4.3 treats fixed
complete-bipartite forbidden differences; an endpoint-additive
assignment in the even-part construction has zero syndrome on a
triangle, which is a legal disagreement of two total orders (012345 and
210345). Thus that branch cannot be used unchanged as the present
injective sketch. No claim about its field-product branch or exhaustive
priority.

F. R. K. Chung, R. L. Graham, P. Frankl and J. B. Shearer, Some
Intersection Theorems for Ordered Sets and Graphs, J. Combin. Theory
Ser. A 43 (1986), 23--37,
\url{https://doi.org/10.1016/0097-3165(86)90019-1} . We inspected the
original pp.~25, 26, 34. Its agreement-set compression requires an
upward-closed agreement property; that hypothesis fails here. In the
edge order of Section 1, the allowed packing difference 691 loses edge
bit 0 to become 690, which is the disagreement of orders 053124 and
520341. Consequently that compression is not automatically valid for
this family.

T. B. Hughes, Triangle Codes of Graphs: Exact Values on Seven and Eight
Vertices, and the Dual Problem on n Vertices, AI-assisted preprint,
manuscript dated 7 December 2026,
\url{https://hexagonmath.org/2612.03561v1} . On 21 December the PDF
endpoint \url{https://hexagonmath.org/pdf/2612.03561v1} served an
11-page copy whose margin identifies hexagon:2612.03561v2; pp.~1 and 4
were visually checked, so the version discrepancy is recorded rather
than silently resolved. The paper reports triangle/odd-cycle containment
codes and their dual avoidance families, with formalization claimed by
the authors and no human mathematical refereeing reported. The
conditions differ from ours: a triangle on labels 0,1,2 is a forbidden
permutation-graph difference here, whereas a 5-cycle on labels 0,1,2,3,4
is a permitted non-permutation difference with no triangle. Indeed the
latter cannot admit a transitive orientation, since the edges of the
chordless odd cycle would have to alternate direction. A single edge is
also forbidden here but satisfies the dual triangle-free condition.
These checks distinguish the models; the source's formal proofs were not
independently replayed.

N. Alon, Graph-codes: questions, results and methods, Japanese J. Math.
21(2), 145--164 (2026), \url{https://doi.org/10.1007/s11537-026-2536-1}
(online 12 July 2026). The official abstract facsimile and issue index
confirm the printed pagination, not the full published proof. We
retrieved the 21-page author manuscript at
\url{https://web.math.princeton.edu/~nalon/PDFS/gcs4.pdf} and examined
Sections 2 and 3. Its binary Cayley graph formulation, spectra and
Shannon-capacity methods are established; Theorem 2.2 addresses
clique-forbidden linear codes rather than our full permutation-graph
forbidden family. The final journal version has not been compared; no
priority clearance is inferred. These related-work updates do not modify
any mathematical theorem, certificate or proof.

S. Chen et al., Shannon Capacity of Finite Graphs: From Finite Codes to
Product Laws, arXiv:2612.24294v1 (15 December 2026),
\url{https://arxiv.org/html/2612.24294v1} . We examined Lemma 8.1 and
the established product-bound framework; it does not provide our
specific 106-term certificate, its uniqueness or the exact affine-sketch
optimum. Current literature search found related graph codes,
permutation-graph representations, graph capacity and nonlinear ranking.
The specific finite certificate and exact joint affine formula are
candidate contributions only. Absence of a matching hit does not
establish novelty. The manuscript has not been peer reviewed.

E. Abbe, N. Alon, A. S. Bandeira and C. Sandon, \emph{Linear Boolean
Classification, Coding and the Critical Problem}, IEEE Trans. Inf.
Theory 62(4), 1667--1673 (April 2016),
\url{https://doi.org/10.1109/TIT.2016.2531085} ; preprint
\url{https://arxiv.org/abs/1401.6528} (25 January 2014). The zero-error
rank minimization in Section 4 is the classical kernel-avoidance
(critical) problem for the forbidden set D\^{}k excluding zero. We do
not claim the formulation is novel. Their Definitions 1 and 2 and
equations (11)-(15), checked in arXiv:1401.6528v3, pp.~5-6, give the
general injective binary-linear compression and kernel-avoidance
framework used here. For one six-symbol block, the general cardinality
bounds give only 10 to 15 bits; the exact 12-bit minimum requires the
specific difference set and certificate proved above. Their
Hamming-annulus specializations do not directly apply to our difference
set. We have not established exhaustive novelty or audited their
complete proof.

Related-work update (the earlier verification; scope only). S. Kopparty,
A. Potukuchi and H. Sha, Error-Correcting Graph Codes, ITCS 2025, LIPIcs
325, 67:1--67:20 (11 February 2025),
\url{https://doi.org/10.4230/LIPIcs.ITCS.2025.67} . Sections 1 and 2
define graph distance as the minimum vertex-cover size of the symmetric
difference. This differs from the permutation-graph forbidden family and
the final-output Hamming substitutions considered here. For example, a
six-vertex path and a five-cycle with an isolated vertex both have five
edges and vertex-cover number three, but only the path is a permutation
graph. Thus the two metrics do not determine membership in D. Their
asymptotic graph-code constructions are relevant context, not a direct
proof of the fixed-order affine-sketch optimum. No comprehensive
priority clearance is inferred.

\subsection{AI assistance and review
status}\label{ai-assistance-and-review-status}

ChatGPT assisted with mathematical derivation, computational
verification, literature retrieval, counterexample search and manuscript
preparation. The contribution is AI-assisted and has not undergone
external peer review. No priority or proprietary-computation performance
claim is made.

\end{document}